\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Least Realizers and First Exits in Collatz Multiplier Corridors},
  pdfauthor={Elias De Jes\'us},
  pdfsubject={Collatz conjecture; least realizers; multiplier corridors},
  pdfkeywords={Collatz conjecture; 3x+1 problem; parity vector; least realizer; stopping time;
    multiplier corridor; Sturmian word; modular inverse; first exit time; record chronology}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Least Realizers and First Exits in Collatz Multiplier Corridors}
\author{Elias De Jes\'us\\[2pt]
\small Independent Researcher \\
\small ORCID: 0009-0007-0190-9143 \quad\textbar\quad \texttt{dejesuselias10@gmail.com}}
\date{20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For the shortcut Collatz map write $C_t=3^{J_t}/2^t$, where $J_t$ counts odd inputs among the
first $t$. Say a positive seed \emph{survives through $T$ in the corridor $[1,K]$} if
$1\le C_t\le K$ for every $t\le T$, let $\tau_K(x)$ be the first date outside the corridor, and
let $R_K(T)$ be the least surviving seed. We prove an exact three-way inversion relating
$R_K(T)$, the latest first exit $\max_{x\le X}\tau_K(x)$, and the minimal attained corridor
width, and we deduce the two directions of the lifetime relationship with their correct strict
inequalities: an exponential floor for $R_K$ is equivalent to a logarithmic bound on exit times.
We then move both parameters. For $3\le K\le 9/2$ we show $R_K(T)$ is a nonincreasing,
right-continuous step function of $K$ which can jump only at the inclusive thresholds
$K_u=\tfrac32 C^{0}_u$ at the zeros $u$ of the critical word; the admissible residue set doubles
at each threshold, but some thresholds leave the minimum unchanged. In the depth direction $R_K(T+1)=R_K(T)$
whenever the site $u=T$ is free, and at a forced date the minimum changes exactly when the
current minimiser exits; at a newly exposed last bit we prove the local identity
$R_{K_u}(u+1)=R_{K_u^-}(u)$. Finally we prove a linear floor that \emph{includes seeds whose
trajectory eventually repeats}: for each fixed $K>3$,
$\liminf_{T\to\infty}R_K(T)/T\ge\bigl(2K\ln 3\,\ln(K/3)\bigr)^{-1}$, with the equivalent
first-exit consequence. A reproducible table gives $R_K(T)$ for every width in $[3,9/2]$ through
$T=109$, in $[3,4]$ through $T=133$ and in $[3,7/2]$ through $T=141$. None of this bears on
unrestricted divergence or on the Collatz conjecture.
\end{abstract}

\section{Introduction}

Fix a bounded corridor $[1,K]$ for the Collatz multiplier and ask for the \emph{smallest}
positive integer whose trajectory stays inside it for at least $T$ steps. Call that integer
$R_K(T)$. Two things can be made harder: one can demand a longer survival time, or one can
narrow the corridor. This note is about how $R_K(T)$ responds to each.

In plain language the lifetime relationship runs in two directions, and both are exact rather
than approximate.

\begin{itemize}[nosep,leftmargin=1.4em]
\item \emph{From minima to lifetimes.} If the least surviving seed is large, then every small
seed must have left the corridor early. Knowing $R_K(T)>X$ tells us that \emph{every} seed up to
$X$ has already failed by date $T$.
\item \emph{From lifetimes to minima.} If some seed below $X$ survives a long time, then the
least surviving seed is at most $X$ for every date it survives. Knowing one long-lived small
seed caps the minimum for a whole range of depths.
\end{itemize}

These are two readings of one correspondence. Both $T\mapsto R_K(T)$ and
$X\mapsto E_K(X)=\max_{x\le X}\tau_K(x)$ are nondecreasing, and each is the \emph{generalised
inverse} of the other: $R_K(T)\le X$ exactly when $E_K(X)>T$. Theorem~\ref{thm:inv} states this
with the inequalities in the right direction, and Corollary~\ref{cor:transfer} converts an exponential
floor on one side into a logarithmic bound on the other. The author's earlier one-sided version,
for the accelerated map with a drift constraint, is \cite[Prop.~3.3, App.~A]{erratum} and
\cite[\S\S6.2--6.3, Props.~6.4--6.6]{eoc}; what is new here is the two-sided corridor, the joint dependence on the
width, and the cycle-inclusive floor of Section~\ref{sec:floor}.

\paragraph{What is used from elsewhere.} The finite parity--residue correspondence is classical
\cite{terras,everett,bernstein,rozier}. That a confined word is the critical word with
\emph{independent} $01\!\to\!10$ swaps, that the available swap sites have density
$\log_3(K/3)$, and that the description is exact precisely on $3<K\le 9/2$, are due to Houze
\cite[\S7, Props.~13 and~16, Rem.~17]{houze}. The modular increment contributed by one swap, the
treatment of an exposed end bit, and the split of the subset-sum search into two sorted lists are
in \cite[\S\S5,7]{rstation}; a closely related affine swap identity is \cite[Prop.~5,
eq.~(3), and \S8]{sturmian}, and the real-series analogue of the single-swap weight is \cite[Lemma~21,
eq.~(34)]{lopezstoll}. We claim priority for none of these. Our additions are the least-seed
function itself as a function of both parameters, its exact step structure
(Sections~\ref{sec:width}--\ref{sec:depth}), the three-way inversion in the two-sided corridor,
the floor of Section~\ref{sec:floor}, and the tables of Section~\ref{sec:comp}. A targeted
literature search did not locate a source tabulating the variable-width least-seed function at
these depths; the search was non-exhaustive and a dataset difference does not establish priority
for a theorem.

\section{Two clocks and one congruence}\label{sec:clocks}

\begin{definition}\label{def:shortcut}
For $x_0=x\ge 1$ put $u_i=x_i\bmod 2$ and $x_{i+1}=(3^{u_i}x_i+u_i)/2$. Set
$J_t=\sum_{i<t}u_i$ and $C_t=3^{J_t}/2^{t}$, so $C_0=1$. The seed \emph{survives through $T$} in
$[1,K]$ if $1\le C_t\le K$ for all $0\le t\le T$; $\tau_K(x)$ is the least $t\ge1$ with
$C_t\notin[1,K]$, and $+\infty$ if there is none. Let
\begin{gather*}
R_K(T)=\min\{x\ge1:\ x \text{ survives through } T\},\\
K_*(X,T)=\min\Bigl\{\max_{0\le t\le T}C_t(x)\;:\;1\le x\le X,\ C_t(x)\ge1\ \text{for all } t\le T\Bigr\},
\end{gather*}
both with the convention $\min\emptyset=+\infty$: $R_K(T)=+\infty$ when no positive seed
survives through $T$, and $K_*(X,T)=+\infty$ when no positive seed $\le X$ passes the lower test
at every date $t\le T$. All the exponents $d_j$ below are positive integers.
\end{definition}

The accelerated clock groups each odd step with the even steps that follow it.

\begin{definition}
For odd $m$ let $d_0,d_1,\dots$ be the odd-to-odd $2$-adic valuations, $S_0=q_0=0$,
$S_{j+1}=S_j+d_j$ and $q_{j+1}=3q_j+2^{S_j}$.
\end{definition}

\begin{proposition}[exact valuation class]\label{prop:class}
Let $d=(d_0,\dots,d_{N-1})$ be a valuation word with $S_N,q_N$ as above. An odd $m$ realises $d$
exactly---that is, $v_2(3m_j+1)=d_j$ for every $j<N$ along its accelerated orbit---if and only if
\begin{equation}\label{eq:class}
m\;\equiv\;3^{-N}\bigl(2^{S_N}-q_N\bigr)\pmod{2^{S_N+1}} .
\end{equation}
\end{proposition}

\begin{proof}
Put $A_j=3^jm+q_j$. From $q_{j+1}=3q_j+2^{S_j}$ we get the recurrence
\begin{equation}\label{eq:Arec}
A_{j+1}=3A_j+2^{S_j},\qquad A_0=m .
\end{equation}
If $m$ realises $d$ exactly, then multiplying $2^{d_j}m_{j+1}=3m_j+1$ by $2^{S_j}$ and iterating
from $j=0$ gives $2^{S_j}m_j=A_j$ for every $j\le N$, with every $m_j$ an odd integer. In
particular $v_2(A_N)=S_N$, so $A_N\equiv2^{S_N}\pmod{2^{S_N+1}}$, which is \eqref{eq:class}.

Conversely assume \eqref{eq:class}. It says exactly $v_2(A_N)=S_N$, and we descend from $j=N-1$
to $j=0$. Suppose $v_2(A_{j+1})=S_{j+1}$. Since $d_j\ge1$ we have $S_{j+1}\ge S_j+1$, so
$A_{j+1}\equiv0\pmod{2^{S_j+1}}$, and \eqref{eq:Arec} gives
\[
3A_j=A_{j+1}-2^{S_j}\equiv-2^{S_j}\equiv2^{S_j}\pmod{2^{S_j+1}} .
\]
As $3$ is odd this forces $v_2(A_j)=S_j$. Hence every $m_j:=A_j/2^{S_j}$ is an odd integer, with
$m_0=m$, and dividing \eqref{eq:Arec} by $2^{S_j}$ gives
$3m_j+1=A_{j+1}/2^{S_j}=2^{d_j}m_{j+1}$ with $m_{j+1}$ odd, so $v_2(3m_j+1)=d_j$ exactly for
every $j<N$. No integrality of the intermediate iterates was assumed.
\end{proof}

Proposition~\ref{prop:class} is \cite[Prop.~2.2 and Cor.~2.3]{erratum}, re-derived here; the
correction there was to the author's own earlier definition, which stated the modulus as
$2^{S_N}$.

\begin{remark}[why the two moduli agree]\label{rem:agree}
Expanding each $d$ as a $1$ followed by $d-1$ zeros turns a valuation word of length $N$ into a
shortcut word of length $S_N$. A shortcut word of length $T$ prescribes exactly $T$ input bits,
hence a residue class modulo $2^T$, and that is all it prescribes. A \emph{completed} accelerated
word of length $N$ prescribes one bit more: it additionally requires the input at date $S_N$ to
be odd. So it is the shortcut word of length $S_N$ \emph{together with} $u_{S_N}=1$, which is a
class modulo $2^{S_N+1}$, exactly half of the class modulo $2^{S_N}$. The two statements are
consistent, and a shortcut prefix must not be identified with a completed accelerated word.
\end{remark}

\begin{example}
Seed $27$ has valuation word $(1,2,1,1,1,1)$ with $S_6=7$. The naive class modulo $2^{7}=128$
contains $27,155,283,\dots$; condition \eqref{eq:class} modulo $2^{8}=256$ selects
$27,283,539,\dots$. The seeds $27$ and $155$ share all seven prescribed input bits, but only
$27$ has an odd terminal state, so $155$ over-values at the sixth symbol \cite[\S2.2]{erratum}.
\end{example}

\section{The inversion and its two readings}\label{sec:inv}

\begin{theorem}[exact inversion]\label{thm:inv}
Fix $K\ge1$ and integers $X,T\ge1$. The following are equivalent:
\[
\text{(i) } R_K(T)\le X;\qquad
\text{(ii) } \max_{1\le x\le X}\tau_K(x)>T;\qquad
\text{(iii) } K_*(X,T)\le K .
\]
Moreover $T\mapsto R_K(T)$ is nondecreasing and $K\mapsto R_K(T)$ is nonincreasing.
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(ii): a seed $x\le X$ surviving through $T$ has $C_t\in[1,K]$ for all $t\le T$,
so $\tau_K(x)>T$. (ii)$\Rightarrow$(iii): such an $x$ satisfies $C_t\ge1$ for all $t\le T$ and
$\max_{t\le T}C_t\le K$, so the minimum defining $K_*$ is over a nonempty set and is $\le K$.
(iii)$\Rightarrow$(i): a minimiser $x\le X$ has $C_t\ge1$ for all $t\le T$ and
$\max_{t\le T}C_t=K_*(X,T)\le K$, hence survives through $T$, so $R_K(T)\le x\le X$.
Monotonicity in $T$ holds because surviving through $T+1$ implies surviving through $T$, and in
$K$ because $[1,K]\subseteq[1,K']$ for $K\le K'$.
\end{proof}

Theorem~\ref{thm:inv} is the generalised inverse of a pair of ordered quantities, and nothing
more; its content is that the three descriptions are the same object. The modular description of
Section~\ref{sec:clocks} is what supplies the seeds.

\begin{corollary}[plateau-end rule]\label{cor:plateau}
Let $m=R_K(T)$ and assume $m<\infty$. Then $R_K(T+1)=m$ if and only if $\tau_K(m)>T+1$; otherwise
$\tau_K(m)=T+1$ and $R_K(T+1)>m$. Consequently $R_K$ is constant on a maximal interval of
depths ending exactly at $\tau_K(m)-1$, and
\[
R_K(T)=\min\{x\ge 1:\ \tau_K(x)>T\},
\]
so the graph of $R_K$ is the inverse staircase of the record chronology of $\tau_K$. If
$\tau_K(m)=\infty$ the plateau is unbounded and $R_K(T')=m$ for every $T'\ge T$.
\end{corollary}

\begin{proof}
$m$ survives through $T$, so $\tau_K(m)\ge T+1$. If $\tau_K(m)>T+1$ then $m$ survives through
$T+1$ and, being minimal already at depth $T$ and the depth-$(T+1)$ survivors being a subset of
the depth-$T$ survivors, it is minimal there too. If $\tau_K(m)=T+1$ then $m$ does not survive
through $T+1$, while $R_K(T+1)\ge R_K(T)=m$ by Theorem~\ref{thm:inv}, so the inequality is
strict. The displayed identity is Theorem~\ref{thm:inv} with $X=x$.
\end{proof}

\begin{corollary}[transfer in both directions]\label{cor:transfer}
Write $E_K(X)=\max_{1\le x\le X}\tau_K(x)$, finite whenever $R_K(T)>X$ for some $T$.
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
\item If $R_K(T)\ge c\,\lambda^{T}$ for all $T\ge T_0$, with $c>0$ and $\lambda>1$, then
$E_K(X)\le\lfloor\log_\lambda(X/c)\rfloor+1$ for all $X\ge c\lambda^{T_0}$; in particular
$E_K(X)$ is finite.
\item If $a>0$, $X_0$ is a positive integer and $E_K(X)\le a\log_2 X+b$ for all $X\ge X_0$, then
$R_K(T)> 2^{(T-b)/a}$ for every $T>a\log_2X_0+b$.
\end{enumerate}
In particular an exponential floor on $R_K$ and a logarithmic bound on the latest first exit are
equivalent up to the constants, with the integer rounding displayed.
\end{corollary}

\begin{proof}
(a) Put $T=\lfloor\log_\lambda(X/c)\rfloor+1\ge T_0$. Then $T>\log_\lambda(X/c)$, so
$R_K(T)\ge c\lambda^{T}>X$, and Theorem~\ref{thm:inv} gives $E_K(X)\le T$. This settles the
rounding and the finiteness at once.
(b) Let $T>a\log_2X_0+b$. If $R_K(T)=+\infty$ there is nothing to prove, so assume it is finite
and put $X=R_K(T)$, a positive integer. First $X>X_0$: indeed $E_K(X_0)\le a\log_2X_0+b<T$, so
no positive seed $\le X_0$ survives through $T$ and Theorem~\ref{thm:inv} gives $R_K(T)>X_0$.
Hence the hypothesis applies at $X$, while $R_K(T)\le X$ gives $E_K(X)>T$ by
Theorem~\ref{thm:inv}. Therefore $T<a\log_2X+b$, and as $a>0$ this is $X>2^{(T-b)/a}$.
\end{proof}

\section{Moving the width}\label{sec:width}

Throughout this section $3\le K\le 9/2$, which is exactly the range in which the description
below is exact \cite[Rem.~17]{houze}. Put $\gamma=\log_32$, $J^0_t=\lceil t\gamma\rceil$,
$b_t=J^0_{t+1}-J^0_t\in\{0,1\}$ and $C^0_t=3^{J^0_t}/2^{t}$; the word $b$ is the critical word,
the unique one admissible at $K=3$ \cite[\S3, Lemma~6]{houze}. Call an index $u$ a
\emph{site} if $b_u=0$. A site is \emph{visible at depth $T$} when $u<T$; at $u=T-1$ only the
first bit of its pair lies inside the window, and we call that site \emph{exposed}. A new site
becomes visible when the depth increases from $T$ to $T+1$ precisely if $u=T$ is a site.

\begin{proposition}[inclusive threshold and increment]\label{prop:thr}
A site $u$ becomes available exactly at
\begin{equation}\label{eq:Ku}
K_u=\frac{3^{J^0_u+1}}{2^{\,u+1}}=\tfrac32\,C^0_u\in(3,9/2],
\end{equation}
the endpoint being inclusive, and replacing the pair $01$ at positions $(u,u+1)$ by $10$ changes
the residue of the seed modulo $2^T$ by exactly $+2^u3^{-(J^0_u+1)}$. If $u=T-1$ only the first
bit of the pair lies inside the window; the change is then $-2^{T-1}3^{-(J^0_u+1)}$, which is the
\emph{same} residue modulo $2^T$ because $2^T\mid 2\cdot 2^{T-1}$.
\end{proposition}

\begin{proof}
From $2^tx_t=3^{J_t}x+P_t$ with $P_0=0$, $P_{t+1}=3^{u_t}P_t+2^tu_t$ one gets
$P_T=\sum_{i<T}u_i2^i3^{J_T-J_{i+1}}$ and hence the inverse parity map
\begin{equation}\label{eq:inverse}
x\equiv-\sum_{i<T}u_i\,2^{i}\,3^{-J_{i+1}}\pmod{2^T},
\end{equation}
which is the classical finite inversion \cite{terras,everett,bernstein,rozier}. For the
critical word it gives the residue $\xi_{0,T}$, defined as
$-\sum_{i<T}b_i2^i3^{-J^0_{i+1}}$. A swap at a site $u$ sets $u_u=1$ and
$u_{u+1}=0$. Since $b_u=0$ we have $J^0_{u+1}=J^0_u$, and the new word has $J_{u+1}=J^0_u+1$; as
$b_{u+1}=1$ we also have $J^0_{u+2}=J^0_u+1$. So the $i=u$ term contributes
$-2^u3^{-(J^0_u+1)}$ and the $i=u+1$ term is removed, contributing $+2^{u+1}3^{-(J^0_u+1)}$; the
net change is $+2^u3^{-(J^0_u+1)}$. All later terms are unchanged because the two swapped bits
leave $J_t$ unchanged for $t\ge u+2$. For \eqref{eq:Ku}, the alternative $10$ raises the
multiplier at the intermediate date from $C^0_u/2$ to $3C^0_u/2$ and returns to $3C^0_u/4$
afterwards, so the swap is admissible precisely when $3C^0_u/2\le K$. The exposed case drops the
$i=u+1$ term, leaving $-2^{T-1}3^{-(J^0_u+1)}$.
\end{proof}

\begin{theorem}[complete residue set and step structure]\label{thm:width}
Fix $T\ge1$ and $3\le K\le9/2$, and let $\sigma_K(T)=\{u<T:\ b_u=0,\ K_u\le K\}$, of size
$j=j_K(T)$. Then the seeds surviving through $T$ in $[1,K]$ are exactly the integers congruent
modulo $2^T$ to
\begin{equation}\label{eq:res}
\xi_{0,T}+\sum_{u\in\sigma}2^{u}3^{-(J^0_u+1)},\qquad \sigma\subseteq\sigma_K(T),
\end{equation}
these $2^{j}$ residues are pairwise distinct and all odd, and
$R_K(T)$ is the least positive one. Consequently, for fixed $T$, $K\mapsto R_K(T)$ is a
nonincreasing, right-continuous step function on $[3,9/2]$ whose jump points lie among the
distinct values $K_u$, and the number of admissible classes doubles at each such threshold.
\end{theorem}

\begin{proof}
That the admissible words are exactly the critical word with an arbitrary subset of the available
swaps---the swaps being independent because a date with critical multiplier in $(2,3)$ is never
immediately followed by another---is \cite[Props.~13 and 16]{houze}; \eqref{eq:res} then follows
from \eqref{eq:inverse} and Proposition~\ref{prop:thr}. For distinctness, let $\sigma\ne\sigma'$
and let $u_0$ be the smallest element of the symmetric difference. The difference of the two sums
is $2^{u_0}\varepsilon$ with $\varepsilon$ odd, and $u_0<T$, so it is nonzero modulo $2^T$. For
parity, $b_0=1$ makes the $i=0$ term of \eqref{eq:inverse} equal to $-3^{-1}$, which is odd; the
sign does not change the parity. Every other term of $\xi_{0,T}$ and every increment carries a
factor $2^{i}$ with $i\ge1$, so all residues in \eqref{eq:res} are odd, none is $0$, and the
least positive representative lies in $[1,2^T)$. Monotonicity and right-continuity are
immediate: $\sigma_K(T)$ grows with $K$, the admissible sets are nested, and the thresholds are
attained because the corridor is closed. Between consecutive thresholds $\sigma_K(T)$ is
constant, so no other $K$ can be a jump point. The thresholds are pairwise distinct because
$K_u$ has reduced denominator exactly $2^{u+1}$, by \eqref{eq:Ku} and the oddness of
$3^{J^0_u+1}$.
\end{proof}

\begin{remark}[the minimum over a doubled set]\label{rem:halfsum}
Let $Q=2^T$ and split the increments into two blocks. Every admissible residue is $(a+b)\bmod Q$
with $a$ in the sorted list of subset sums of the first block shifted by $\xi_{0,T}$ and $b$ in
the sorted list for the second. Since $0\le a,b<Q$, either $a+b<Q$ and the value is $a+b$, or
$a+b\ge Q$ and it is $a+b-Q$. For each $b$ the first case is minimised by the least $a$ and the
second by the least $a\ge Q-b$; no other $a$ can beat these. Hence two sorted lists and one
binary search per $b$ give the exact positive minimum, and $a+b=Q$ never occurs because one list
is odd and the other even. This is the split used in \cite[\S5]{rstation}.
\end{remark}

\begin{proposition}[density of sites]\label{prop:density}
The number of sites $u<T$ with $K_u\le K$ is $\bigl(\log_3(K/3)+o(1)\bigr)T$.
\end{proposition}

\begin{proof}
$\log_3C^0_u=\lceil u\gamma\rceil-u\gamma=1-\{u\gamma\}$ for $u\gamma\notin\mathbb Z$, so
$K_u\le K$ reads $\{u\gamma\}\ge1-\log_3(2K/3)$, and $b_u=0$ is a further arc condition. The
sequence $(\{u\gamma\})$ is equidistributed \cite{kuipers}, and the resulting arc has length
$\log_3(K/3)$; this is \cite[Props.~13, 16]{houze}, where the corresponding count of admissible
words is shown to be exactly $2^{\#\text{sites}}$ with rate $\log_3(K/3)$.
\end{proof}

\section{Moving the depth}\label{sec:depth}

\begin{theorem}\label{thm:depth}
Fix $3\le K\le9/2$.
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
\item If $u=T$ is a site with $K_T\le K$, then $R_K(T+1)=R_K(T)$.
\item Otherwise $R_K(T+1)=R_K(T)$ if and only if $\tau_K(R_K(T))>T+1$, and $R_K(T+1)>R_K(T)$
exactly when $\tau_K(R_K(T))=T+1$.
\item At a newly exposed last bit, $R_{K_u}(u+1)=R_{K_u^-}(u)$, where the superscript denotes the
left limit in $K$. Equivalently
$R_{K_u^-}(u+1)-R_{K_u}(u+1)=R_{K_u^-}(u+1)-R_{K_u^-}(u)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $T$ is an available site then $b_T=0$ and both values of the input bit at date $T$ are
admissible, so every residue admissible at depth $T$ has both of its lifts admissible at depth
$T+1$; in particular the minimiser survives and, by Corollary~\ref{cor:plateau}, remains minimal.
(b) is Corollary~\ref{cor:plateau}.
(c) At depth $u$ the site $u$ does not exist, so $\sigma_{K_u}(u)=\sigma_{K_u^-}(u)$ and the
depth-$u$ admissible sets at $K_u$ and at $K_u^-$ coincide; call the set of their least positive
representatives $A\subseteq[1,2^u)$. At depth $u+1$ and cap $K_u$ the bit at position $u$ is
free by (a), so the admissible residues modulo $2^{u+1}$ are exactly $\{a,\,a+2^u:\ a\in A\}$.
Every $a$ is smaller than every $a'+2^u$, hence the minimum is $\min A=R_{K_u^-}(u)$.
\end{proof}

\begin{example}[$u=2$, $K_u=27/8$]\label{ex:u2}
Here $J^0_2=2$ and $K_2=3^3/2^3=27/8$. At depth $3$ the site $u=2$ is exposed, and crossing the
threshold enlarges the admissible set modulo $8$ from $\{3\}$ to $\{3,7\}$; the minimum stays
$3$, in agreement with Theorem~\ref{thm:depth}(c). At depth $4$ the site is an ordinary one, the
added residue is $2^2\cdot3^{-3}=4\cdot27^{-1}\equiv12\pmod{16}$, and the admissible class $11$
for $3\le K<27/8$ acquires the partner $11+12\equiv7\pmod{16}$, which is the new minimum for
$27/8\le K\le9/2$. \textbf{A threshold crossing therefore need not lower the minimum at the depth
where the site first becomes visible, and the identity in Theorem~\ref{thm:depth}(c) does not
assert that a later drop must occur immediately.}
\end{example}

\section{A linear floor that includes repeating seeds}\label{sec:floor}

All the structure above is finite. We now prove an asymptotic floor valid for every seed,
including one whose trajectory eventually repeats, i.e. enters a cycle. Write
$h=H_2(\gamma)=0.94995552718\ldots$ for the binary entropy of $\gamma$, as in
\cite[Prop.~13]{houze}.

\begin{theorem}\label{thm:floor}
Fix $K>3$. Then
\begin{equation}\label{eq:floor}
\liminf_{T\to\infty}\frac{R_K(T)}{T}\;\ge\;\frac{1}{2K\ln 3\,\ln(K/3)} .
\end{equation}
More generally, fix $\eta>0$ and $0<\alpha<1-h$; then uniformly for
$3+\eta\le K=K(T)\le T^{\alpha}$, one cap being chosen per horizon and held fixed throughout its
prefix, every seed surviving through $T$ satisfies
$x\ge(1-o(1))\,T/\bigl(2K\ln3\,\ln(K/3)\bigr)$.
\end{theorem}

\begin{proof}
Put $D_i=(4x_i+1)/C_i$. Since $C_{i+1}=3^{u_i}C_i/2$ and $4x_{i+1}+1=2\cdot3^{u_i}x_i+2u_i+1$,
\[
D_{i+1}-D_i=\frac{1}{C_i}\Bigl(\frac{4u_i+2}{3^{u_i}}-1\Bigr)=\frac1{C_i}
\]
on \emph{both} branches ($2-1$ and $6/3-1$), so $D_i=4x+1+\sum_{s<i}1/C_s$. Also
$2^ix_i=3^{J_i}x+P_i$ gives $x_i=C_i\bigl(x+\sum_{s<i}u_s/(3C_s)\bigr)\le K(x+i/3)$.

Let $A>1/(2\ln3\,\ln(1+\eta/3))$ be fixed. If $x>AT/K$ the conclusion already holds, so assume
$x\le AT/K$; for fixed $K$ this is exactly the assumption that $x/T$ is bounded along a
subsequence violating \eqref{eq:floor}. Choose $h<\beta<1-\alpha$ and $U=\lfloor T^\beta\rfloor$,
so $U+k\le T$ for large $T$ with $k$ as follows. All of $x_0,\dots,x_{U-1}$ are at most
$K(x+U/3)\le AT+KU/3=O_A(T)$, so there is $k=\log_2T+O_A(1)$ with $2^k$ strictly above all of
them; the first $k$ parities after date $i$ determine $x_i\bmod 2^k$ and hence $x_i$.

Suppose these $U$ states were distinct. Choose $I$ uniformly in $\{0,\dots,U-1\}$; then
$I\mapsto(u_I,\dots,u_{I+k-1})$ is injective, so the word has entropy $\log_2U$. Position $s$ is
odd with probability $(J_{U+s}-J_s)/U$, and confinement gives $0\le J_t-t\gamma\le\log_3K$ for
$t\le T$, so this probability is $\gamma+O(\log_3K/U)$ uniformly in $s$. Subadditivity of entropy
(no independence is used; this is an average over overlapping windows) gives
$\log_2U\le k\,(h+o(1))$, i.e. $\beta\le h+o(1)$, contradicting $\beta>h$. Hence there are
$a\ge0$ and $p\ge1$ with $a+p\le U$ and $x_{a}=x_{a+p}$.

From date $a$ the parity sequence is periodic with period $p$. Put $r=C_{a+p}/C_a=3^{d}/2^{p}$.
Since $D$ is strictly increasing and $x_{a+p}=x_a$, we get $1/C_{a+p}>1/C_a$, hence $0<r<1$, and
$C_{i+p}=rC_i$ for all $a\le i\le T-p$. Also $D_{a+p}=D_a/r$, so
\begin{equation}\label{eq:recip}
\Bigl(\frac1r-1\Bigr)D_a=\sum_{i=a}^{a+p-1}\frac1{C_i}.
\end{equation}

By equidistribution of $(\{j\gamma\})$ \cite{kuipers} there is $j\in[T-\lfloor\sqrt
T\rfloor,T]$ with $0<\{j\gamma\}=o(1)$; the estimate is uniform in the initial phase because the
Erd\H os--Tur\'an bound involves only the exponential sums of $\gamma$. For such $j$,
$C_j\ge3^{\lceil j\gamma\rceil-j\gamma}=3^{1-\{j\gamma\}}=3-o(1)$. Writing $j=a+\ell p+b$ with
$0\le b<p$ we get $3-o(1)\le C_j=r^{\ell}C_{a+b}\le Kr^{\ell}$ and
$\ell=(1+o(1))T/p$, whence
\begin{equation}\label{eq:lnr}
-\ln r\le(1+o(1))\frac{p}{T}\,\ln(K/3).
\end{equation}
Here the additive error inside $\ln(K/3)+o(1)$ is absorbed into the displayed relative error
\emph{because} $K\ge3+\eta$, so that $\ln(K/3)\ge\ln(1+\eta/3)>0$ is bounded away from zero.
The fixed gap permits both the earlier uniform choice of $A$ and the present relative-error
estimate. At $K=3$ the reciprocal in \eqref{eq:floor} is undefined, and
Remark~\ref{rem:constants} treats that endpoint separately. Because
$p\le U\le T^{\beta}$ with $\beta<1$, and $\ln K=O(\ln T)$, the right side of \eqref{eq:lnr} is
$O\bigl(T^{\beta-1}\ln T\bigr)=o(1)$; a bounded $p$ would leave finitely many values of $r<1$
and so a fixed positive $-\ln r$, hence $p\to\infty$ and $1/r-1=(1+o(1))(-\ln r)$.

Finally, $C_i\le K$ and the integrality of $J_i$ give $J_i\le\lfloor\log_3K+i\gamma\rfloor$ and
therefore $1/C_i=2^i/3^{J_i}\ge3^{\{\log_3K+i\gamma\}}/K$. Applying the same uniform rotation
estimate to the $p$ dates from $a$, and using $\int_0^1 3^{s}\,ds=2/\ln3$,
\[
\sum_{i=a}^{a+p-1}\frac1{C_i}\;\ge\;\Bigl(\frac{2}{\ln3}-o(1)\Bigr)\frac{p}{K}.
\]
Substituting this and \eqref{eq:lnr} into \eqref{eq:recip}, and $D_a\le 4x+1+a\le 4x+1+U$ with
$U=o\bigl(T/(K\ln(K/3))\bigr)$, the factor $p$ cancels and
\[
4x\;\ge\;(1-o(1))\,\frac{2}{\ln 3}\cdot\frac{T}{K\ln(K/3)},
\]
which is the assertion. For fixed $K$ this contradicts any sequence violating \eqref{eq:floor} by
a fixed proportion.
\end{proof}

\begin{corollary}\label{cor:exit}
For fixed $K>3$, $\;\max_{1\le x\le X}\tau_K(x)\le\bigl(2K\ln3\,\ln(K/3)+o(1)\bigr)X$ as
$X\to\infty$.
\end{corollary}

\begin{proof}
$E_K(X):=\max_{x\le X}\tau_K(x)$ is finite for every $X$: by \eqref{eq:floor} we have
$R_K(T)>X$ once $T$ is large, and Theorem~\ref{thm:inv} then gives $E_K(X)\le T$. If $E_K(X)$
stays bounded as $X\to\infty$ the claim is trivial, so assume it grows and put $T=E_K(X)-1$.
Then $E_K(X)>T$, so $R_K(T)\le X$ by Theorem~\ref{thm:inv}, and Theorem~\ref{thm:floor} gives
$(1-o(1))T\le 2K\ln3\,\ln(K/3)\,X$. Substituting $T=E_K(X)-1$ gives the assertion.
\end{proof}

\begin{remark}\label{rem:constants}
At $K=9/2$ the denominator of \eqref{eq:floor} is $9\ln3\,\ln(3/2)\approx4.00904055$, so the
constant is $\approx0.24943624$, and the constant in Corollary~\ref{cor:exit} is
$\approx4.00904055$. The bound is far weaker than what the tables of Section~\ref{sec:comp}
display, and no finite table can confirm or refute it. Its interest is that it is unconditional
and covers seeds that enter a cycle, for which the usual distinct-state counting is unavailable.
The two $o(1)$ terms come from the discrepancy of the rotation by $\gamma$ and are ineffective
as written; an effective irrationality measure for $\log_32$ would make them effective, which we
have not carried out. At $K=3$ the statement \eqref{eq:floor} is empty, its right-hand side
being undefined; the limiting conclusion there is separate, and follows from monotonicity in
$K$: since $R_3(T)\ge R_K(T)$ for every $K>3$, \eqref{eq:floor} gives
$\liminf_T R_3(T)/T\ge\bigl(2K\ln3\,\ln(K/3)\bigr)^{-1}$ for every $K>3$, and letting
$K\downarrow3$ yields $R_3(T)/T\to\infty$.
\end{remark}

\begin{remark}[the distinct-state comparison]\label{rem:distinct}
Fix $3<K\le9/2$ and $w=\log_3(K/3)$, and suppose in addition that the states
$x_0,\dots,x_T$ of a surviving orbit are \emph{pairwise distinct}. Then a stronger, polynomial
floor is available. The count we use is
\begin{equation}\label{eq:factorcount}
\#\{\text{length-}k\text{ windows of a }K\text{-confined word}\}\;\le\;2^{wk+o(k)} .
\end{equation}
For the proof of \eqref{eq:factorcount}: a window is determined by the translated critical
coding on it together with the swaps affecting it, including a swap entering across its left
edge, by \cite[Props.~13 and 16]{houze} and \cite[\S5]{rstation}. The eligibility endpoints for
the $k$ positions, together with the endpoints for the possible entering swap, cut the phase
circle into $O(k)$ arcs, individual endpoints included. On each arc the set of eligible sites is
constant, and uniform discrepancy for the irrational rotation by $\gamma$ gives $wk+o(k)$ of
them, with at most a bounded number of extra boundary choices. Summing $O(k)$ arcs each
contributing $2^{wk+o(k)}$ absorbs the phase factor into the exponent and gives
\eqref{eq:factorcount}; we do not claim the sharper $O(k)2^{wk}$, which would need a
discrepancy estimate we have not proved.

Now set $k=\lceil\log_2\bigl(K(x+T/3)\bigr)\rceil+1$, so that $2^{k}$ exceeds every state and
equal length-$k$ input blocks force equal states, by the parity correspondence \eqref{eq:inverse}.
If $k>T/2$ then, $k$ being an integer, $k\ge\lfloor T/2\rfloor+1$, so
$K(x+T/3)>2^{\lfloor T/2\rfloor-1}$ and the claimed floor holds outright for large $T$.
Otherwise $k\le T/2$, so the windows starting at the $T-k+1\ge T/2$ positions
$0,\dots,T-k$ lie inside the observed range and must be pairwise distinct; \eqref{eq:factorcount}
then gives $T/2\le2^{wk+o(k)}$, hence $k\ge(1-o(1))\log_2 T/w$ and
$K(x+T/3)\ge T^{1/w-o(1)}$. Since $1/w>1$ the term $T/3$ is dominated, and $x\ge T^{1/w-o(1)}$.

This is a comparison separate from Theorem~\ref{thm:floor}: it assumes distinctness and so says
nothing about cyclic seeds, which is precisely the case Theorem~\ref{thm:floor} covers.
\end{remark}

\section{Computations}\label{sec:comp}

All comparisons are exact integer or rational comparisons; code, data and checksums accompany
this note. The width table records, for every depth $T$, the successive inclusive left endpoints
of the exact partition of the width interval and the least seed on each piece: $3222$ rows in
total, namely $141$ initial rows and $3081$ threshold additions, of which exactly $1573$
strictly lower the minimum. The caps are $9/2$ for $T\le109$, $4$ for $110\le T\le133$ and
$7/2$ for $134\le T\le141$. The three fixed-width extracts have $383$ rows altogether.

\begin{table}[h]
\centering
\small
\begin{tabular}{llll}
\toprule
$T$ & $3\le K<27/8$ & $27/8\le K<243/64$ & $243/64\le K\le 9/2$\\
\midrule
$4$ & $11$ & $7$ & $7$\\
$5$ & $27$ & $7$ & $7$\\
$6$ & $59$ & $7$ & $7$\\
$7$ & $123$ & $71$ & $39$\\
\bottomrule
\end{tabular}
\caption{The width partition at small depths. At $T=6$ the site $u=5$ becomes available at
$K=243/64$ without changing the minimum.}\label{tab:width}
\end{table}

\begin{table}[h]
\centering
\small
\begin{tabular}{rrrl@{\qquad}rrrl}
\toprule
$T$ & sites & $R_{9/2}(T)$ & event & $T$ & sites & $R_{9/2}(T)$ & event\\
\midrule
$20$ & $7$ & $1863$ & replacement & $25$ & $9$ & $3751$ & free-hold\\
$21$ & $7$ & $1863$ & forced-hold & $26$ & $9$ & $106235$ & replacement\\
$22$ & $8$ & $1863$ & free-hold   & $27$ & $9$ & $106235$ & forced-hold\\
$23$ & $8$ & $3751$ & replacement & $28$ & $10$ & $106235$ & free-hold\\
$24$ & $8$ & $3751$ & forced-hold & $29$ & $10$ & $844871$ & replacement\\
\bottomrule
\end{tabular}
\caption{A depth window at $K=9/2$. A free-hold occurs when a new site makes both lifts legal
(Theorem~\ref{thm:depth}(a)); a replacement occurs exactly at the depth where the previous
minimiser exits (Theorem~\ref{thm:depth}(b)).}\label{tab:depth}
\end{table}

\paragraph{A latest first exit, and both edges at once.} At $K=9/2$, the latest first exit is
$26$ for every integer $X$ with $3751\le X<106235$; this record value is Theorem~\ref{thm:inv}
applied to $R(25)=3751$ and $R(26)=106235$. Which seeds attain it, and in which direction they
leave, is a separate matter and was settled by an exhaustive scan of $1\le x<106235$: for
$3751\le X<58439$ only $3751$ attains the record, and for $58439\le X<106235$ exactly $3751$ and
$58439$ attain it. The first of these exits below $1$ and the second above $9/2$, with
multipliers $3^{16}/2^{26}$ and $3^{18}/2^{26}$ respectively. The next record seed, $106235$,
survives through step $28$ and exits above $9/2$ at step $29$. So the first-exit date alone does
not determine the direction, which is the point of Section~\ref{sec:scope}. The step-$26$ figure
for this corridor is already recorded in \cite[\S7]{rstation}, where the maximum exit date over
$2\le x<2^{16}$ is likewise $26$, together with a proof that the coefficient and physical
classifications agree there; the uniqueness statement and the opposite directions above are the
present addition. The multiplier corridor of Definition~\ref{def:shortcut} and the band
$[x,9x/2]$ of the actual states are different objects and must not be identified in general.

\paragraph{Exact rate tests.} All of these are exact integer comparisons of powers. At $K=9/2$
the inequality $R(T)^{100}>2^{47T}$ holds for every $20\le T\le109$ and fails with $48$ in place
of $47$. At $K=4$ the largest integer exponent valid for every $20\le T\le133$ is $59$; in
particular the rounded value $0.60$ is \emph{not} a valid exact bound, failing at $T=33$, where
$R=844871$ and $\log_2R/T=0.596617\ldots$. At $K=7/2$ the tested interval is $20\le T\le141$.
Minima of $\log_2R(T)/T$ over $T\ge20$ occur at $T=52$, $33$ and $25$ for $K=7/2$, $4$ and $9/2$
respectively. No fitted slope is quoted anywhere; these are finite statements about the tested
intervals and carry no asymptotic content.

\paragraph{Verification, by method and by scope.} Four different tests were run, and they do not
all establish the same thing.
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item \emph{Regeneration.} All $3222$ width rows --- $141$ initial rows and $3081$ threshold
additions, of which $1573$ strictly lower the minimum --- and all $383$ fixed-width rows were
regenerated by the subset-sum construction of Theorem~\ref{thm:width} with a
meet-in-the-middle minimum, in an implementation sharing no code with the first. The two agree
row by row.
\item \emph{Replay.} Every tabulated minimum was re-tested by direct iteration of the map,
confirming that it survives to the stated depth within the stated width.
\item \emph{Complete residue sets.} Through $T=29$ the full admissible sets were built by
breadth-first $2$-adic lifting, which uses only the map and the exact corridor test and assumes
no threshold, swap freedom or anchor formula, and were compared with \eqref{eq:res} at every
width threshold, exposed sites included. The increment of Proposition~\ref{prop:thr} was checked
at every site of every depth $3\le T\le19$ by rebuilding the swapped word from scratch.
\item \emph{Exhaustive seed scan.} Each seed $1\le x\le2^{21}$ was visited once in increasing
order, tracking the running maximum multiplier by integer comparisons and stopping at the first
lower exit or at the first multiplier above $9/2$. For each of the $3222$ threshold rows this
returns the least surviving seed in that range, or records that none is present. Exactly $167$
rows have their tabulated minimum at most $2^{21}$, and the scan reproduces each of those $167$
minima; for the remaining $3055$ rows the scan certifies only the lower bound
$R>2^{21}$, which is consistent with, and weaker than, the tabulated value.
\end{enumerate}
A deterministic cross-check compared the three constructions on the $100$
pairs $(T,K)$ with $T\in\{1,\dots,20\}$ and $K\in\{3,\,27/8,\,7/2,\,4,\,9/2\}$, and found no
disagreement. Only
test~(i) establishes every tabulated minimum; tests~(ii)--(iv) confirm membership, the residue
structure and a prefix of the table respectively.

\paragraph{Machine-checked fragment.} Part of the development has been formalised in Lean~4
with \texttt{mathlib}. Selected identities, the finite inverse implications and the worked
examples have Lean proofs: the exact increment $D_{t+1}-D_t=1/C_t$ on both branches, its
telescoping, the repeat identity \eqref{eq:recip} and $0<r<1$; the shortcut residue class and the
terminal-parity statement of Remark~\ref{rem:agree}; the count identity of
Proposition~\ref{prop:thr} for one swap and the threshold \eqref{eq:Ku}; and
Example~\ref{ex:u2} by exact evaluation. The frontier statements carry the relevant nonemptiness
hypotheses explicitly, and the two declarations corresponding to Corollary~\ref{cor:transfer}
implement the witness implications; the logarithm and rounding arguments of that corollary are
the ones given here. Theorem~\ref{thm:floor} has only a \emph{conditional} Lean reduction, which
assumes the two analytic estimates; its full asymptotic proof and Corollary~\ref{cor:exit}
remain outside the formalisation.

\section{Scope}\label{sec:scope}

A bounded corridor has two edges, and a trajectory may leave through the upper one; the exit
direction is not determined by any statement above, and $\tau_K$ records only the date. In
particular nothing here excludes unrestricted divergence: the zero-confinement condition
$C_t\ge1$ alone, with no upper cap, is a strictly weaker hypothesis than membership of $[1,K]$,
and a finite upper barrier permits upper exits. Theorem~\ref{thm:floor} is a lower bound on a
ratio, not an asymptotic equivalent, and it says nothing about which edge is crossed. The
coefficient exit studied here is also not the first descent of the actual trajectory below its
seed; historical stopping-time records \cite{leavens,oliveira} must not be identified with it.
Nothing in this note proves or disproves the Collatz conjecture.

\end{document}